\documentclass[11pt]{amsart}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,booktabs,longtable,array,float}
\usepackage{xcolor}
\usepackage{xurl}
\usepackage{hyperref}
\hypersetup{colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black}
\allowdisplaybreaks
\title[Explicit series for the four-loop electron $g-2$]{Explicit series completing the four-loop\\ electron $g-2$ and Dirac form factor slope}
\author{Shankar Sivarajan}
\makeatletter
\g@addto@macro\@setauthors{%
  \par\smallskip
  \begingroup\centering\footnotesize
  Department of Computational Medicine and Bioinformatics\\
  University of Michigan, Ann Arbor, MI, USA\\
  \href{mailto:sivarajn@umich.edu}{\texttt{sivarajn@umich.edu}}\par
  \endgroup}
\makeatother

\begin{document}

\begin{abstract}
Laporta's expressions for the mass-independent four-loop QED contributions to the electron $g-2$ and the slope of the Dirac form factor are analytical except for six constants from two non-planar topologies, previously known only numerically. We give explicit expressions for all six, completing both quantities in terms of known constants, one-dimensional elliptic integrals, and convergent power series whose terms follow from linear recurrences with rational coefficients. All six reduce to known constants, fifteen on-shell coefficients of four-loop integrals common to both quantities, and a combination of Bessel moments and $\ln24$; each of the fifteen is given as a power series about $p^2=0$, evaluated at $p^2=1$, with explicit start values. Evaluated from those start values alone, the series reproduce the contributions of the six constants to $g-2$ and the slope to better than $10^{-33}$. As in Laporta's work, the relations to known constants are identified from high-precision evaluations---using his published results to fix two of the six---and the resulting expressions reproduce all published digits of both quantities (more than 1100 each).
\end{abstract}

\maketitle

\section{Introduction}
The magnetic moment of the electron differs slightly from the value $g=2$ of Dirac's theory. The anomaly $a_e=(g-2)/2$ is given in quantum electrodynamics (QED) as a power series in $\alpha/\pi$, where
$\alpha\approx1/137$ is the fine-structure constant. The magnetic moment is measured to 0.13 parts in $10^{12}$~\cite{Fan}, and its theoretical prediction requires the series through fifth order~\cite{AKN,Volkov}.
The coefficient of order $n$ is a sum of Feynman integrals with $n$ loops, whose values are periods in the sense of algebraic geometry. Identities among them reduce the sum to a limited number of \emph{master integrals}, raising the question of which numbers these are. If only the electron and the photon are included, the coefficients are pure numbers. The first three are known analytically, in terms of zeta values, logarithms, and polylogarithms~\cite{LR96}. For the fourth, Laporta computed
\begin{equation*}
a_e^{(4)}=-1.912245764926445574\ldots
\end{equation*}
to 1100 digits and fitted an analytical expression to this value~\cite{Lap17}. The expression contains harmonic polylogarithms at roots of unity, one-dimensional integrals over products of complete
elliptic integrals, and one term, $U$, built from six master-integral coefficients known only numerically. These belong to topologies 81 and 83 of Ref.~\cite{Lap17}, both non-planar.
The four-loop slope of the Dirac form factor has the same structure, with the same six numbers in a term $U'$~\cite{Lap19}.

This note gives explicit expressions for the six numbers, and hence for $U$ and $U'$, the parts missing from the analytical expressions of Refs.~\cite{Lap17,Lap19}. By an explicit expression we mean a finite rational combination of known constants and convergent series whose terms follow from linear recurrences with rational coefficients. The series are expansions of four-loop self-mass integrals in powers of $p^2$ about $p^2=0$ (where they reduce to vacuum integrals), evaluated on the mass shell $p^2=1$.

Related work addresses other parts of the problem. The on-shell sunrise integrals, which supply some of the known elliptic constants, are treated in
Refs.~\cite{Lap08,BBBG,Bro16,Zhou}. The electron self-energy is known through three loops in terms of iterated integrals~\cite{Duhr}. At four loops, a planar ladder family has been computed in the same way; on the mass
shell it contains the non-polylogarithmic constants of the planar part of $g-2$~\cite{FMNT}. Topologies 81 and 83 do not belong to this family.

Section~\ref{sec:result} states the result. Sections~\ref{sec:series} and~\ref{sec:start} define the series and their start values, Section~\ref{sec:num} evaluates them, and
Section~\ref{sec:search} describes a search for a simpler form. Section~\ref{sec:status} summarizes the logical status of each part.

\section{Result}\label{sec:result}
The term in question is~\cite{Lap17}
\begin{equation}
U=-\tfrac{541}{300}C_{81a}-\tfrac{629}{60}C_{81b}+\tfrac{49}{3}C_{81c}-\tfrac{327}{160}C_{83a}+\tfrac{49}{36}C_{83b}+\tfrac{37}{6}C_{83c}.
\label{eq:U}
\end{equation}
The corresponding term in the slope $F_1'(0)$ contains the same constants~\cite{Lap19},
\begin{equation}
U'=\tfrac{174623}{288000}C_{81a}+\tfrac{29479}{7200}C_{81b}-\tfrac{43}{6}C_{81c}+\tfrac{10871}{14400}C_{83a}-\tfrac{157}{1620}C_{83b}-\tfrac{95}{24}C_{83c}.
\label{eq:Up}
\end{equation}
Let $M_{81}(a_1,\dots,a_9;a_{10},\dots,a_{14})$ and $M_{83}(\dots)$ be the four-loop self-mass integrals of the two families in
Table~\ref{tab:fam}, and let $[I]_o$ denote the coefficient of $\epsilon^o$ in $I/\Gamma(1+\epsilon)^4$, with $d=4-2\epsilon$. Trailing zeros after the semicolon are omitted. At $p^2=1$,
\begin{align}
C_{81a}&=-[M_{81}(1,1,1,1,1,1,1,1,1)]_0,\label{eq:c81a}\\
C_{81b}&=\begin{aligned}[t]\tfrac12\big[&M_{81}(1,1,1,1,1,1,1,1,1;-1,0,0,0,0)+M_{81}(1,1,1,1,1,0,1,1,1)\\
&-M_{81}(1,1,1,1,1,1,1,1,0)-M_{81}(1,0,1,1,1,1,1,1,1)\big]_0+C_{81a},\end{aligned}\\
C_{83a}&=-[M_{83}(1,1,1,1,1,1,1,1,1)]_0,\\
C_{83b}&=\begin{aligned}[t]\tfrac32\big[&M_{83}(1,1,1,0,1,1,1,1,1)+2M_{83}(1,1,1,1,1,1,1,1,1)\\
&-M_{83}(1,1,1,1,1,1,1,1,1;-1,0,0,0,0)\big]_0,\end{aligned}\label{eq:c83b}
\end{align}
and
\begin{equation}
C_{81c}=\sum_{i=1}^{16}\alpha_i m_i+\sum_{j=1}^{41}\alpha'_j\kappa_j,\qquad
C_{83c}=\sum_{i=1}^{16}\beta_i m_i+\sum_{j=1}^{41}\beta'_j\kappa_j.\label{eq:cc}
\end{equation}
The $m_i$ are the sixteen on-shell coefficients of Table~\ref{tab:num}. The $\kappa_j$ are the constants of weight at most seven listed in
Table~\ref{tab:const} (Appendix~\ref{app:coef}) and defined in Appendix~\ref{app:const}; they belong to the set occurring in the known parts of the four-loop anomaly and slope. The coefficients in
(\ref{eq:c81a})--(\ref{eq:c83b}) and the $m_i$ are given by the power series of Section~\ref{sec:series}.

\begin{table}[H]
\centering\footnotesize
\begin{tabular}{@{}r@{\;\;}l@{\;\;}l@{}}
\toprule
& $M_{81}$ & $M_{83}$\\
\midrule
1--4 & $k^2-1,\;(k+s-r)^2-1,\;r^2,\;s^2$ & $k^2-1,\;(k-r)^2-1,\;(k-s)^2-1,\;(k-s+t)^2-1$\\
5--8 & $t^2,\;(r-s-t)^2,\;(p-r)^2-1,\;(p-r+t)^2-1$ & $r^2,\;t^2,\;s^2,\;(r+t-s)^2$\\
9 & $(p-r+s+t)^2-1$ & $(p-r-t)^2-1$\\
10--12 & $(k-p)^2,\;(k-r)^2,\;(k+s)^2$ & $(k-p)^2,\;(k-r-p)^2,\;(k-s-p)^2$\\
13--14 & $(k-t)^2,\;(p-s)^2$ & $(k-s+t-p)^2,\;(k-t)^2$\\
\bottomrule
\end{tabular}
\caption{Inverse propagators $D_1,\dots,D_{14}$. The integrals are $\int\prod_{l}\frac{d^dl}{i\pi^{d/2}}\prod_iD_i^{-a_i}$ over $l=k,r,s,t$, in
Minkowski space with unit electron mass.}
\label{tab:fam}
\end{table}

\begin{table}[H]
\centering\footnotesize
\begin{tabular}{llrrr}
\toprule
& definition & value & $\alpha_i$ ($C_{81c}$) & $\beta_i$ ($C_{83c}$)\\
\midrule
\csname @@input\endcsname u_tables/numbers.tex
\bottomrule
\end{tabular}
\caption{The on-shell numbers in (\ref{eq:cc}).}
\label{tab:num}
\end{table}

\subsection*{Compact form}
The constants $C_{81a},C_{81b},C_{83a},C_{83b}$ are combinations of the $\kappa_j$ and four of the $m_i$:
\begin{align*}
C_{81a}&=-\tfrac{20}3m_4+\cdots,&C_{81b}&=\tfrac14m_2-\tfrac53m_4+\cdots,\\
C_{83a}&=\tfrac{40}3m_{14}+\cdots,&C_{83b}&=-\tfrac32m_{13}-40m_{14}+\cdots,
\end{align*}
where the dots stand for the following combinations of constants, respectively:
\begin{quote}\raggedright\small\setlength{\baselineskip}{17pt}
\csname @@input\endcsname u_tables/four_b.tex
\end{quote}
Hence
\begin{equation}
U=\sum_{i=1}^{16}u_im_i+\sum_{j=1}^{41}u'_j\kappa_j,\qquad U'=\sum_{i=1}^{16}v_im_i+\sum_{j=1}^{41}v'_j\kappa_j,
\label{eq:compact}
\end{equation}
with the coefficients of Tables~\ref{tab:cnum} and~\ref{tab:ccon}. Using on-shell values accurate to more than 1120 digits (Section~\ref{sec:num}), (\ref{eq:compact}) reproduces all published digits of both $g-2$ and the slope, with differences of $3\times10^{-1115}$ and $1\times10^{-1118}$, respectively.

The number $m_8$ belongs to the on-shell sunrise integral with five massive lines~\cite{Lap08} and has a closed form in terms of Bessel moments. With
\begin{equation}
\mathcal{A}_c=\int_0^\infty I_0K_0^5\,y^c\,dy,\qquad \mathcal{B}_c=\int_0^\infty\big(\pi^2I_0^2K_0^4-K_0^6\big)\,y^c\,dy,
\end{equation}
where the Bessel functions have argument $y$,
\begin{equation}
m_8=-\tfrac1{1620}\Big[100705-65592\mathcal{A}_1+865728\mathcal{A}_3+10368\ln24\,(2\mathcal{A}_1-13\mathcal{A}_3)+8640\,(2\mathcal{B}_1-13\mathcal{B}_3)\Big].
\label{eq:m8}
\end{equation}
Identified numerically, this relation holds to more than 770 digits. Here $\mathcal{A}_1=\tfrac12\pi^2L(f,2)$, where $f$ is the newform of weight 4 and level 6, as is known from the theory of Bessel moments~\cite{BBBG,Bro16,Zhou}. Thus both $U$ and $U'$ require fifteen series.

\begin{table}[H]
\centering\footnotesize\renewcommand{\arraystretch}{1.15}
\begin{tabular}{lrr}
\toprule
& $u_i$ ($g-2$) & $v_i$ (slope)\\
\midrule
\csname @@input\endcsname u_tables/compact_numbers.tex
\bottomrule
\end{tabular}
\caption{Coefficients of the on-shell numbers in (\ref{eq:compact}).}
\label{tab:cnum}
\end{table}

\section{The power series}\label{sec:series}
Let $x=p^2$. Integration by parts~\cite{Lap00,Kira} reduces each family to a vector $M(x,\epsilon)$ of master integrals, 92 for $M_{81}$ and 53
for $M_{83}$, which obeys
\begin{equation}
\frac{dM}{dx}=A(x,\epsilon)\,M
\end{equation}
with $A$ rational in $x$ and $\epsilon$ over $\mathbb{Q}$. The physical solution is regular at $x=0$. At $x=0$, every integral reduces to a four-loop
vacuum integral, so that $M(0,\epsilon)=B(\epsilon)V(\epsilon)$, where $B$ is an exact rational matrix and $V$ contains 22 (for $M_{81}$) or 26 (for $M_{83}$) vacuum master integrals.

Suitable integer weights $s_i$ and $k_i$ yield a rescaled vector $N$ with components $N_i=x^{s_i}\epsilon^{k_i}M_i$, satisfying a system with a simple pole at $x=0$ and no pole in $\epsilon$:
\begin{equation}
x\,q(x,\epsilon)\,N'=P(x,\epsilon)\,N,\qquad q=\sum_iq_ix^i,\quad P=\sum_iP_ix^i.
\end{equation}
Each coefficient $N_n$ in the expansion $N=\sum_nN_nx^n$ is computed as a truncated series in $\epsilon$ from
\begin{equation}
N_n=(n\,q_0-P_0)^{-1}\sum_{i\ge1}\big(P_i-(n-i)\,q_i\big)N_{n-i},\qquad n\ge1.
\label{eq:rec}
\end{equation}
For $M_{83}$, the matrix $nq_0-P_0$ is invertible at $\epsilon=0$ for all $n\ge1$; for $M_{81}$, its inverse has a simple pole in
$\epsilon$ at $n=1$, costing one order in $\epsilon$. An on-shell coefficient is then
\begin{equation}
[M_i(1)]_o=\sum_{n\ge0}a_n,\qquad a_n=[N_{n+s_i,\,i}]_{o+k_i}.
\end{equation}
For $M_{83}$, the nearest singular point of the physical solution is $x=1$ itself. Among the $m_i$ from this family, the series for $m_8,\dots,m_{11}$ converge
geometrically, while for the remaining $m_i$, as well as for $C_{83a}$ and $C_{83b}$, the terms $a_n$ fall faster than $n^{-3}$. For $M_{81}$, the terms needed here fall roughly as $n^{-2}$ up to logarithms. The
convergence follows from the expansion about the mass shell (Section~\ref{sec:num}). The differential equation for $M_{81}$ also has singular points inside the unit disk---the nearest at $x=\frac19$---where
the physical solution is regular. With exact start values, these singular points have no effect; in a numerical evaluation, any error in the start values grows as $9^n$.

Not every on-shell integral can be used in (\ref{eq:cc}). The series for $M_{81}(1,1,1,1,1,1,1,1,2)$, for example, diverges at $x=1$, so that
integral is eliminated using an exact relation among the on-shell coefficients.

\section{Start values}\label{sec:start}
By (\ref{eq:rec}), every $a_n$ is a finite linear combination of the Laurent coefficients of the vacuum integrals $V$. Only the following coefficients enter:
for $C_{81a},C_{81b},C_{83a},C_{83b}$, the poles and finite parts; for $C_{81c},C_{83c}$, additionally the 56
coefficients of order $\epsilon^1$ and $\epsilon^2$ in Table~\ref{tab:eps}. Each of them is one of the following (Appendix~\ref{app:start}):
\begin{itemize}
\item a rational combination of known constants;
\item equal, or related by an exact linear relation, to others in the list;
\item a series. Assign squared mass $z$ to one massive line of the vacuum integral. The resulting integral $I(z)$ obeys a linear differential equation in $z$ with rational
coefficients, and near $z=0$,
\begin{equation}
I(z)=\sum_bz^{-b\epsilon}\sum_nI^{(b)}_n(\epsilon)\,z^n,\qquad I(1)=\sum_n\Big(\sum_bI_n^{(b)}(\epsilon)\Big),
\end{equation}
where $b$ labels the regions of soft loop momenta and the $I_n^{(b)}$ follow from a recurrence of the form (\ref{eq:rec}). The initial coefficients $I_n^{(b)}$ are linear combinations, with coefficients rational in $\epsilon$, of products of $\Gamma$ functions and the simpler vacuum
integrals of Table~\ref{tab:inputs}.
\end{itemize}
For the integrals of $V_{83}$, a single system of 32 functions (with $z$ on the line $r+t$) yields all their series at once, with terms falling as $0.24^n$. The remaining series belong to $V_{81b}$ and follow from systems
of 7, 9, and 22 functions with $z$ on the line $k$ (Table~\ref{tab:ser}). They are summed at $z=\frac23$ and continued to $z=1$ via the Taylor series about $z=\frac23$, whose terms fall as $2^{-n}$.

\section{Numerical evaluation}\label{sec:num}
\subsection*{Evaluation from the explicit start values} At $x=1$, the terms $a_n$ of most series fall only as a power of $n$, so the series are summed inside their disk of convergence and matched to an expansion about $x=1$ given by a second recurrence. Let $u=1-x$.
Multiplying the $N_i$ by powers of $u$ (and, for $M_{81}$, replacing one of them by a linear combination of two) gives a vector $G$ satisfying
\begin{equation}
u\,Q(u,\epsilon)\,\frac{dG}{du}=\Omega(u,\epsilon)\,G,\qquad Q(0,\epsilon)=1,
\end{equation}
where $Q$ and $\Omega$ are polynomials in $u$ with exact coefficients. At each order $e$ in $\epsilon$,
\begin{equation}
G^{(e)}=\sum_{j,k}G^{(e)}_{jk}\,u^j\ln^ku,
\label{eq:local}
\end{equation}
and the coefficients follow from a recurrence of the form (\ref{eq:rec}). The exponents start at the eigenvalues of $\Omega(0,0)$, which are $0,\dots,5$ for $M_{83}$ and $-1,\dots,5,\frac32,\frac52$ for $M_{81}$.
Each order has one free constant for every eigenvalue (counting multiplicity, 53 or 92 in total), fixed by matching to the values of the $N_i$ at a point $x_0$ where both expansions converge geometrically; no further order in $\epsilon$ is lost. The on-shell value is the coefficient of $u^0\ln^0u$.

Table~\ref{tab:res} lists the results obtained from the explicit start values of Section~\ref{sec:start} (evaluated to about 720 digits), using 149 terms of the series at $x=0$ and 190 at $x=1$ for $M_{81}$ ($x_0=\frac{11}{20}$), and 200 of each for $M_{83}$ ($x_0=\frac12$).
These reproduce $U$ and $U'$ to $5\times10^{-34}$ and $3\times10^{-34}$, respectively. For the integrals used here, the coefficients of all terms $u^j\ln^ku$ with $j<1$ other than $u^0\ln^0u$ vanish within the numerical error (below $10^{-33}$). The leading non-analytic term is therefore of order $u\ln^ku$ or smaller, so the terms $a_n$ fall at least as fast as $n^{-2}$ up to logarithms, and the series converge at $x=1$.

\begin{table}[htbp]
\centering
\begin{tabular}{lrr}
\toprule
& from explicit start values & difference\\
\midrule
$C_{81a}$ & $116.694585791186600526332510987653$ & $-6\times10^{-35}$\\
$C_{81b}$ & $-8.748320323814631572671010051472$ & $-8\times10^{-36}$\\
$C_{81c}$ & $-0.236085277120339887503638687667$ & $4\times10^{-36}$\\
$C_{83a}$ & $2.771191986145520146810618363218$ & $6\times10^{-56}$\\
$C_{83b}$ & $-0.807847353263827557176395243854$ & $2\times10^{-57}$\\
$C_{83c}$ & $-0.434702618543809180642530601495$ & $4\times10^{-35}$\\
\midrule
$U$ & $-132.027597619729495491707871522091$ & $5\times10^{-34}$\\
$U'$ & $40.520106727663067648614920217822$ & $-3\times10^{-34}$\\
\bottomrule
\end{tabular}
\caption{Values of the six constants, $U$, and $U'$ computed from the explicit start values, together with their differences from the reference values (obtained from Refs.~\cite{Lap17,Lap19}; see Section~\ref{sec:status}).}
\label{tab:res}
\end{table}

\subsection*{High-precision values} The values of the $m_i$ accurate to more than 1120 digits (used in Sections~\ref{sec:result}, \ref{sec:search}, and~\ref{sec:status}) are obtained in a similar way, keeping the $\epsilon$-dependence of the
exponents. The vacuum integrals are first computed by numerically solving the differential equations in the squared mass $z$ of one line from $z=0$ to $z=1$.
The power series in $x$ is then summed at $x=\frac1{18}$ for $M_{81}$ and at $x=\frac14$ for $M_{83}$, and the differential equation in $x$ is solved by Taylor steps up to
$x=\frac12$. There the solution is matched to the expansions about the mass shell,
\begin{equation}
M(x)=\sum_k u^{-k\epsilon}\sum_nM^{(k)}_n(\epsilon,\ln u)\,u^n.
\end{equation}
The on-shell value is the coefficient of $u^0$ in the part with $k=0$. The calculation is performed in 4000-bit arithmetic to 24 orders in $\epsilon$, yielding more than 1120 digits for every $m_i$. All results pass independent internal cross-checks, including 237 linear relations among the on-shell coefficients of $M_{81}$ and known constants, as well as a lower-precision recomputation.

\section{Search for a simpler form}\label{sec:search}
We searched for rational relations between the numbers in this note and a larger set of constants by lattice reduction at 700 digits. Each lattice contains the numbers, 55 known constants (those of
Table~\ref{tab:const} and additional ones of the same classes), and one group of candidates: Bessel moments $\int I_0^aK_0^by^c\ln^ky\,dy$ with $a+b=5,6$ and $k\le2$; values $L(f,s)$ ($1\le s\le7$) of newforms with rational coefficients of weight 2, 3, or 4 and level up to 34; and products of
complete elliptic integrals at the singular points $p^2=0$ and $9$ of the top sector of $M_{83}$---each multiplied by $1,\sqrt3,\sqrt5,\sqrt{15}$, powers of $\pi$, and (for the main candidates) $\ln2$, $\ln3$, and $\zeta_3$.
\begin{itemize}\itemsep0pt
\item For the six constants taken jointly, 353 groups yield no relation.
\item For the $m_i$, the same groups yield (\ref{eq:m8}) and no other new relation.
\item For the remaining fifteen $m_i$, 452 groups (including products with two logarithms) yield no relation.
\end{itemize}
As a control, each lattice included a synthetic rational relation among the other elements; it was recovered in every case. Relations with much larger coefficients or with constants outside these groups are not
excluded.

\section{Status of the results}\label{sec:status}
\subsection*{Derived} The differential equations, the maps $B$, the recurrences, and the set of start values that enter follow from exact integration-by-parts reductions.

\subsection*{Identified numerically} As in Ref.~\cite{Lap17}, relations to known constants are obtained by lattice reduction from high-precision evaluations. For $C_{81c}$ and $C_{83c}$, reference values accurate to more than 1100 digits follow directly from Refs.~\cite{Lap17,Lap19} together with $C_{81a},C_{81b},C_{83a},C_{83b}$, which are evaluated from (\ref{eq:c81a})--(\ref{eq:c83b}) independently of the published values. Modulo exact linear relations among the on-shell $\epsilon$-coefficients, the relations in (\ref{eq:cc}) are identified from roughly 700 digits and confirmed across more than 400 additional independent digits, reproducing all remaining published digits of both $g-2$ and the slope via (\ref{eq:U}) and~(\ref{eq:Up}), respectively. The closed forms of the start values are established in the same way and hold to at least 700 digits.

\subsection*{Observed} The possible exponents at $x=1$ follow from the differential equations. The vanishing of the terms that would spoil convergence at $x=1$ is verified numerically to $10^{-33}$ (Section~\ref{sec:num}).

\section{Conclusions}
With the expressions given here, every term in the mass-independent four-loop $g-2$ and in the four-loop slope of the Dirac form factor is explicit: a known constant, a one-dimensional integral over elliptic integrals,
or a convergent series with computable terms. The last part of the calculation previously known only numerically reduces to fifteen such series, common to both quantities.

Two natural next steps remain: deriving analytically the relations that---here, as in the rest of the four-loop expression~\cite{Lap17}---are identified numerically, and expressing the fifteen numbers in terms of other known functions, such as iterated
integrals of the periods occurring in the differential equations.

\section*{Data and programs}
The matrices $A$ and $B$, the systems in $z$ with their initial coefficients, start values, coefficients, high-precision evaluations, and verification programs are available at
\begin{center}\url{https://github.com/shankarsivarajan/feynman-closed-forms}.\end{center}

\section*{Acknowledgments}
The author expresses gratitude for the contributions of several versions of Claude and Gemini.

\appendix
\section{Constants}\label{app:const}
Here $\ell=\ln2$, $\zeta_n=\zeta(n)$, $\lambda_n=\mathrm{Li}_n(\frac12)$, $c_n=\mathrm{Cl}_n(\frac\pi3)$, and $G=\mathrm{Cl}_2(\frac\pi2)$. The symbol $H$ denotes harmonic polylogarithms~\cite{RV},
with $\bar1=-1$, $b_6=H_{0,0,0,0,1,1}(\tfrac12)$, $b_7=H_{0,0,0,0,0,1,1}(\tfrac12)$, $d_7=H_{0,0,0,0,1,\bar1,\bar1}(1)$, $\omega=e^{i\pi/3}$.
\begin{align*}
t_4&=\lambda_4+\tfrac{\ell^4}{24},\qquad t_5=\lambda_5+\tfrac{\zeta_2\ell^3}{12}-\tfrac{\ell^5}{120},\\
t_{61}&=b_6-\lambda_5\ell+\zeta_5\ell+\tfrac{\zeta_3\ell^3}{6}-\tfrac{\zeta_2\ell^4}{12}+\tfrac{\ell^6}{144},\qquad t_{62}=\lambda_6-\tfrac{\zeta_2\ell^4}{48}+\tfrac{\ell^6}{720},\\
t_{71}&=d_7-2b_6\ell+4\lambda_6\ell+2\lambda_5\ell^2-\tfrac{49}{32}\zeta_3^2\ell-\tfrac{95}{32}\zeta_5\ell^2+\tfrac{\zeta_4\ell^3}{8}-\tfrac{\zeta_3\ell^4}{3}+\tfrac{\zeta_2\ell^5}{12}-\tfrac{\ell^7}{120},\\
t_{72}&=b_7-3\lambda_7-\lambda_6\ell-\tfrac{\zeta_5\ell^2}{2}+\tfrac{\zeta_4\ell^3}{48}-\tfrac{\zeta_3\ell^4}{24}+\tfrac{\zeta_2\ell^5}{120}-\tfrac{\ell^7}{1680},\\
t_{73}&=\zeta_2\ell\big(\lambda_4-\tfrac{\zeta_2\ell^2}{4}+\tfrac{7}{16}\zeta_3\ell+\tfrac{\ell^4}{24}\big),\qquad
v_{65}=\mathrm{Re}\,H_{0,0,0,1,0,1}(\omega)+c_2c_4.
\end{align*}
The elliptic constants are built from
\begin{gather*}
f_m(i,j,k)=\int_1^9ds\,\Delta_m(s)\,\big(s-\tfrac95\big)\ln^i(9-s)\,\ln^j(s-1)\,\ln^ks,\qquad \Delta_1=D_1^2,\quad \Delta_2=D_1D_2,\\
D_1=\frac{\pi}{\mathrm{agm}\big(4s^{1/4},\sqrt{(\sqrt s+3)(\sqrt s-1)^3}\big)},\qquad
D_2=\frac{\sqrt3\,\pi}{\mathrm{agm}\big(4s^{1/4},\sqrt{(3-\sqrt s)(\sqrt s+1)^3}\big)},
\end{gather*}
where $\mathrm{agm}$ denotes the arithmetic-geometric mean. In terms of these,
\begin{align*}
e_{61}&=\pi\big(f_2(0,2,0)-\tfrac94\ell f_2(0,0,1)\big),\qquad
e_{62}=\pi\big(f_2(0,1,1)-\tfrac38f_2(0,0,2)-\tfrac32\ell f_2(0,0,1)\big),\\
e_{71}&=\pi\big(f_2(2,1,0)+\tfrac73f_2(1,2,0)-2f_2(1,1,1)+\tfrac{40}{27}f_2(0,3,0)-\tfrac73f_2(0,2,1)+f_2(0,1,2)\\
&\qquad-30\ell f_2(0,2,0)+45\ell f_2(0,1,1)-\tfrac{135}{8}\ell f_2(0,0,2)\big),\\
e_{72}&=\pi\big(f_2(2,0,1)+\tfrac{14}3f_2(1,2,0)-2f_2(1,1,1)-2f_2(1,0,2)-\tfrac{370}{27}f_2(0,3,0)+\tfrac{85}3f_2(0,2,1)\\
&\qquad-22f_2(0,1,2)+7f_2(0,0,3)+11\zeta_2f_2(0,0,1)-20\ell f_2(0,2,0)\\
&\qquad+30\ell f_2(0,1,1)-\tfrac{45}4\ell f_2(0,0,2)\big),\\
e_{73}&=\zeta_2\big(f_1(1,0,1)-f_1(0,1,1)+\tfrac14f_1(0,0,2)\big),\qquad
e_{74}=\zeta_2\big(f_1(0,2,0)-\tfrac32f_1(0,1,1)+\tfrac9{16}f_1(0,0,2)\big).
\end{align*}
The hypergeometric constants $B_3$ and $C_3$ are
\begin{align*}
B_3&=\tfrac43\pi^{3/2}\Big[\tfrac{\Gamma(\frac76)^2\Gamma(\frac13)}{\Gamma(\frac23)^2\Gamma(\frac56)}\,{}_4F_3\big(\tfrac16,\tfrac13,\tfrac13,\tfrac12;\tfrac56,\tfrac56,\tfrac23;1\big)
+\tfrac{\Gamma(\frac56)^2\Gamma(-\frac13)}{\Gamma(\frac13)^2\Gamma(\frac16)}\,{}_4F_3\big(\tfrac12,\tfrac23,\tfrac23,\tfrac56;\tfrac76,\tfrac76,\tfrac43;1\big)\Big],\\
C_3&=\tfrac{486\pi^2}{1925}\,{}_7F_6\big(\tfrac74,-\tfrac13,\tfrac13,\tfrac23,\tfrac43,\tfrac32,\tfrac32;\tfrac34,1,\tfrac76,\tfrac{11}6,\tfrac{13}6,\tfrac{17}6;1\big).
\end{align*}
The start values also contain $L_2=\mathrm{Cl}_2(\frac{2\pi}3)=\frac23c_2$,
\begin{equation*}
L_n=-\int_0^{2\pi/3}\ln^{n-1}\!\big(2\sin\tfrac\theta2\big)\,d\theta\quad(n=3,4),\qquad k_n=\int_0^\infty y^nK_0(y)^5\,dy.
\end{equation*}

\section{Coefficients of the constants}\label{app:coef}
{\footnotesize
\begin{longtable}{lrr}
\caption{The constants in (\ref{eq:cc}) and their coefficients. The notation is that of Appendix~\ref{app:const}.}\label{tab:const}\\
\toprule
$\kappa_j$ & $\alpha'_j$ ($C_{81c}$) & $\beta'_j$ ($C_{83c}$)\\
\midrule
\endfirsthead
\toprule
$\kappa_j$ & $\alpha'_j$ ($C_{81c}$) & $\beta'_j$ ($C_{83c}$)\\
\midrule
\endhead
\csname @@input\endcsname u_tables/constants.tex
\bottomrule
\end{longtable}}

{\footnotesize
\begin{longtable}{lrr}
\caption{Coefficients of the constants in (\ref{eq:compact}).}\label{tab:ccon}\\
\toprule
$\kappa_j$ & $u'_j$ ($g-2$) & $v'_j$ (slope)\\
\midrule
\endfirsthead
\toprule
$\kappa_j$ & $u'_j$ ($g-2$) & $v'_j$ (slope)\\
\midrule
\endhead
\csname @@input\endcsname u_tables/compact_constants.tex
\bottomrule
\end{longtable}}

\section{Start values}\label{app:start}
The vacuum integrals have loop momenta $k,r,s,t$, the measure of Table~\ref{tab:fam}, and the inverse propagators:
\begin{center}\small
\begin{tabular}{ll}
\toprule
$V_{81a}$ & $k^2-1,\;(k+s-r)^2-1,\;r^2,\;s^2,\;t^2,\;(r-s-t)^2,\;(r-t)^2-1,\;(k-r)^2,\;(k+s)^2,\;(k-t)^2$\\
$V_{81b}$ & as $V_{81a}$, with $(r-s-t)^2-1$\\
$V_{81d}$ & as $V_{81a}$, with $r^2-1$ and $(r-s-t)^2-1$\\
$V_{83}$ & $k^2-1,\;(k-r)^2-1,\;(k-s)^2-1,\;(k-s+t)^2-1,\;r^2,\;t^2,\;s^2,\;(r+t-s)^2,\;(r+t)^2-1,\;(k-t)^2$\\
\bottomrule
\end{tabular}
\end{center}
Table~\ref{tab:poles} gives the coefficients of $e^{4\gamma\epsilon}V$ (denoted $\{V\}_o$ at order $\epsilon^o$), and Table~\ref{tab:eps} gives those of $V/\Gamma(1+\epsilon)^4$ (denoted $[V]_o$). The two
normalizations differ by $e^{4\gamma\epsilon}\,\Gamma(1+\epsilon)^4=\exp\big(4\sum_{k\ge2}(-1)^k\zeta_k\epsilon^k/k\big)$. Table~\ref{tab:ser} identifies the system for each series: system~1 is that of $V_{83}$, while systems~2, 3, and~4 are those of $V_{81b}$, with 7, 9, and 22 functions, respectively. Table~\ref{tab:inputs} lists the integrals entering the initial coefficients of these systems,
\begin{equation*}
J=\int\prod_{l=1}^L\frac{d^dk_l}{\pi^{d/2}}\,\prod_i\frac1{P_i},
\end{equation*}
with Euclidean loop momenta $k,r,s,t$ ($L=4$) or $k,r,s$ ($L=3$). The series in Table~\ref{tab:inputs} follow in the same way from systems of 15 functions ($J_{16}$) and 12 functions ($J_{17}$), with $z$ on the first massive line listed.

\footnotesize\renewcommand{\arraystretch}{1.3}
\begin{longtable}{lr>{\raggedright\arraybackslash}p{0.62\textwidth}}
\caption{Poles and finite parts of the vacuum integrals (times $e^{4\gamma\epsilon}$).}\label{tab:poles}\\
\toprule
integral & order & coefficient\\
\midrule
\endfirsthead
\toprule
integral & order & coefficient\\
\midrule
\endhead
\csname @@input\endcsname u_tables/start_poles.tex
\bottomrule
\end{longtable}

\begin{longtable}{lr>{\raggedright\arraybackslash}p{0.62\textwidth}}
\caption{Coefficients of order $\epsilon^1$ and $\epsilon^2$ of $V/\Gamma(1+\epsilon)^4$.}\label{tab:eps}\\
\toprule
integral & order & coefficient\\
\midrule
\endfirsthead
\toprule
integral & order & coefficient\\
\midrule
\endhead
\csname @@input\endcsname u_tables/start_eps.tex
\bottomrule
\end{longtable}

\begin{longtable}{lrc>{\raggedright\arraybackslash}p{0.41\textwidth}}
\caption{The series of Tables~\ref{tab:poles} and~\ref{tab:eps}: system in $z$ and expression in terms of integrals of that system.}\label{tab:ser}\\
\toprule
integral & order & system & expression\\
\midrule
\endfirsthead
\toprule
integral & order & system & expression\\
\midrule
\endhead
\csname @@input\endcsname u_tables/series.tex
\bottomrule
\end{longtable}

\begin{longtable}{lr>{\raggedright\arraybackslash}p{0.82\textwidth}}
\caption{The integrals $J_i$: denominators $P_i$ and Laurent coefficients of $J_i/\Gamma(1+\epsilon)^L$.}\label{tab:inputs}\\
\toprule
 & order & coefficient\\
\midrule
\endfirsthead
\toprule
 & order & coefficient\\
\midrule
\endhead
\csname @@input\endcsname u_tables/inputs.tex
\bottomrule
\end{longtable}

\normalsize\renewcommand{\arraystretch}{1}
{\raggedright
}
\end{document}